\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{mathtools,amsthm,amssymb}
\usepackage{txfonts}
\usepackage{microtype}
\usepackage[letterpaper,textwidth=160mm,textheight=235mm,centering]{geometry}
\usepackage{indentfirst,needspace,cite}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}{Lemma}[section]
\newtheorem{prob}{Problem}[section]
\newcommand{\F}{\mathcal F}
\newcommand{\cG}{\mathcal G}

\newcounter{casegroup}
\newcounter{case}[casegroup]

\newcommand{\resetcases}{\stepcounter{casegroup}}
\newenvironment{case}[2][1.5mm]{%
  \vspace{#1}%
  \noindent\refstepcounter{case}\textbf{Case \thecase.} #2%
  \space\vspace{1mm}%
}{}
\makeatletter
\renewcommand{\@maketitle}{%
  \newpage\null\vskip 1em
  \begin{center}
    {\Large\@title\par}%
    \ifx\@author\@empty\else
      \vskip 1em{\normalsize\begin{tabular}[t]{c}\@author\end{tabular}\par}%
    \fi
    \ifx\@date\@empty\else\vskip .75em{\normalsize\@date\par}\fi
  \end{center}\par\vskip 1em}
\makeatother

\hypersetup{pdfauthor={Ao Fan, Ruifang Liu},
 pdftitle={A Brualdi-Hoffman problem for connected graphs without a perfect matching},
 pdfkeywords={Perfect matching, spectral radius, connected graph, extremal graph}}

\begin{document}

\title{A Brualdi--Hoffman problem for connected graphs\\
without a perfect matching\thanks{Supported by the National Natural Science
Foundation of China (No. 12371361) and the Distinguished Youth Foundation
of Henan Province (No. 242300421045).}}
\author{{\bfseries Ao Fan, Ruifang Liu}\thanks{Corresponding author.
E-mail addresses: rfliu@zzu.edu.cn (R. Liu),
fanaozzu@163.com (A. Fan).}\\
{\footnotesize School of Mathematics and Statistics, Zhengzhou University, Zhengzhou, Henan 450001, China}}
\date{}
\maketitle

\noindent{\large\bfseries Abstract}\quad
Rowlinson [Linear Algebra Appl., 1988] proved a conjecture of Brualdi
and Hoffman on the maximum spectral radius of a graph with a given
number of edges. We determine the maximum spectral radius among
connected graphs of even order with $m$ edges and no perfect matching.
For every admissible $m$, the extremal graph is unique up to isomorphism.
Except when $m=9$ or $18$, it is obtained by adding a dominating
vertex to the disjoint union of a quasi-complete graph and at least
two isolated vertices. For $m=9$ the extremal graph is the join of an
edge and four isolated vertices. For $m=18$ it is the join of a triangle
and five isolated vertices.

The main step is to determine the maximum spectral radius among all
connected graphs with $m$ edges and at least $N$ vertices, where $N$
is the least even integer satisfying $N\ge4$ and
$m\le\binom{N-2}{2}+2$. The unique extremal graph in this class
has order $N$. The two exceptions arise precisely when a connected
graph of smaller even order with $m$ edges can lack a perfect matching.

\begin{flushleft}
\end{flushleft}

\section{Introduction}

All graphs considered in this paper are finite and simple.
For a graph $G$, let $V(G)$ and $E(G)$ denote its vertex set and
edge set, respectively. Its \emph{order} is $n=|V(G)|$ and its
\emph{size} is $e(G)=|E(G)|$. The \emph{spectral radius} $\rho(G)$
is the largest eigenvalue of the adjacency matrix $A(G)$. A
\emph{matching} in $G$ is a set of pairwise vertex-disjoint edges.
The largest size of a matching is the \emph{matching number} $\nu(G)$.
A matching is \emph{perfect} if it covers every vertex of $G$.

Which graphs with $m$ edges have the largest spectral radius?
Brualdi and Hoffman \cite{bh} answered this question when $m$ is a
triangular number. To state their conjecture for arbitrary $m$,
write $K_j$ for the complete graph
of order $j$ and let $T_j=\binom j2$ for every integer $j\ge0$.
Each nonnegative integer $e$ has a unique representation
$e=T_j+t$ with $j\ge1$ and $0\le t<j$. The \emph{quasi-complete
graph} $R_e$ is $K_j$ if $t=0$. If $t>0$, it is obtained from $K_j$
by adding a vertex adjacent to exactly $t$ vertices of the clique.
Brualdi and Hoffman conjectured that $R_m$ attains the maximum.
Rowlinson \cite{row} proved their conjecture and showed that the
extremal graph is unique up to isolated vertices.

One can also prescribe the order or the matching number.
For connected graphs of given order and size, Stevanovi\'c
determined all extremal graphs (see Theorem~1 of \cite{stev}).
Ma, Shan and Chen determined the extremal graphs of size $m$ and
matching number $\beta$ for all integers $m\ge\beta\ge2$
(see Theorem~1.1 of \cite{ma}). Their result allows disconnected
graphs and describes the extremal graphs up to isolated vertices.

In this paper we fix the size and require that the graph have no
perfect matching. We restrict attention to graphs of even order,
since every graph of odd order satisfies this condition. We also
require connectivity, since adding isolated vertices preserves both
the size and the spectral radius and can destroy a perfect matching.
For even $n$, the matching condition is $\nu(G)\le n/2-1$, so the
upper bound on the matching number varies with the order.
For each positive integer $m$, let $\F_m$ denote the family of
connected graphs of even order with $m$ edges and no perfect matching.

\begin{prob}\label{prob:main}
For $\F_m\ne\varnothing$, determine the maximum spectral radius of a
graph in $\F_m$ and characterize all graphs attaining it.
\end{prob}

For connected graphs of fixed even order $n\ge4$ without a perfect
matching, Suil O obtained sharp upper bounds on the spectral radius
and the size (see Theorems~1.1 and~1.2 of \cite{o}). The size bound
is $T_{n-2}+2$ except at orders six and eight, where it is $9$ and
$18$, respectively. This bound suggests a lower limit on the order
in Problem~\ref{prob:main}. The spectral bound for fixed order alone
does not settle the problem, since a graph attaining that bound
need not have the prescribed size.

We use the following notation. For $v\in V(G)$, let $\Lambda_G(v)$
denote its neighborhood. For $X\subseteq V(G)$, write $G[X]$ for
the subgraph induced by $X$ and $G-X=G[V(G)\setminus X]$. Denote the
complement of $G$ by $\overline G$. For two vertex-disjoint graphs
$G_1$ and $G_2$, let $G_1\cup G_2$ be their disjoint union and
$G_1\vee G_2$ their \emph{join}, obtained by adding all edges between
$V(G_1)$ and $V(G_2)$. We write $jK_1$ for $j$ isolated vertices,
with $0K_1$ denoting the empty graph. A \emph{dominating vertex}
is adjacent to every other vertex. A \emph{leaf} is a vertex of
degree one. For terminology and notation not defined here, we refer
to \cite{bondy,godsil}.

The family $\F_m$ is empty for $m=1,2,4$. Indeed, a connected graph
with $m$ edges has at most $m+1$ vertices. For $m=1$ the only
possibility is $K_2$, and for $m=2$ the order is odd. For $m=4$
the only connected graphs of even order are a cycle of length four
and a triangle with a pendant edge, both of which have a perfect
matching.

Henceforth assume that $m=3$ or $m\ge5$. Let $N=N(m)$ be the least
even integer such that $N\ge4$ and $m\le T_{N-2}+2$. Set $e_0=m-N+1$.
Then $0\le e_0\le T_{N-3}$. The upper bound follows from the
definition of $N$. The lower bound holds for $N=4,6$, and for
$N\ge8$ the minimality of $N$ gives $m\ge T_{N-4}+3\ge N-1$.

For integers $b\ge1$ and $0\le e\le T_b$, let $Q_{b,e}$ be the
graph obtained by adding $b-|V(R_e)|$ isolated vertices to $R_e$.
Define
\[
 D_m=K_1\vee Q_{N-1,e_0}
     \cong K_1\vee\bigl(Q_{N-3,e_0}\cup2K_1\bigr).
\]
The graph $D_m$ has order $N$ and size $m$. Since two leaves have
a common neighbor, $D_m$ has no perfect matching. Thus $\F_m$ is
nonempty. Let
\[
 G_m=
 \begin{cases}
 K_2\vee4K_1,&m=9,\\
 K_3\vee5K_1,&m=18,\\
 D_m,&\text{otherwise}.
 \end{cases}
\]
In each exceptional graph the independent set is larger than the
clique, so $G_m\in\F_m$ in these cases as well. Our first theorem
answers Problem~\ref{prob:main}.

\begin{thm}\label{thm:matching}
Let $m=3$ or $m\ge5$. If $G\in\F_m$, then
$\rho(G)\le\rho(G_m)$, with equality if and only if $G\cong G_m$.
\end{thm}

The two exceptional graphs have orders six and eight, whereas
$N(9)=8$ and $N(18)=10$. Once the order is at least $N$, we can
drop both the parity and the matching conditions. Let $\cG_m$ be
the family of all connected graphs of size $m$ and order at least $N$.

\begin{thm}\label{thm:order}
Let $m=3$ or $m\ge5$. If $G\in\cG_m$, then
$\rho(G)\le\rho(D_m)$, with equality if and only if $G\cong D_m$.
\end{thm}

The example $m=8$ illustrates why prescribing the matching number
leads to a different problem. Both $R_8$ and $D_8$ have matching
number two. The former has order five and maximizes the spectral
radius among all graphs of size eight, whereas the latter has order
six and is the unique extremal graph in $\F_8$.

The main difficulty in Theorem~\ref{thm:order} is to compare graphs
of different orders. We first order the vertices of an extremal
graph by their entries in a positive eigenvector. The vertices
outside a suitable clique form an independent set with nested
neighborhoods (see Lemma~\ref{lem:structure}). By comparing two bounds
on the sum of their squared degrees, we show that the order is $N$
and that sufficiently many leaves share a neighbor
(see Lemmas~\ref{lem:bound} and~\ref{lem:squares}). We can then
determine the arrangement of the missing edges among the remaining
vertices (see Lemma~\ref{lem:missing}).

Section~\ref{sec:prelim} contains the preliminary results.
We prove Theorem~\ref{thm:order} in Section~\ref{sec:order} and
deduce Theorem~\ref{thm:matching} in Section~\ref{sec:matching}.
In Section~\ref{sec:remarks} we consider graphs in which every
matching leaves at least four vertices uncovered.

\section{Preliminaries}\label{sec:prelim}

By the Perron--Frobenius theorem, if $G$ is connected, then $A(G)$
has a positive eigenvector corresponding to $\rho(G)$. We call any
such vector a \emph{Perron vector} of $G$.

We first describe the clique and the leaves in $D_m$. Choose the
integers $s\ge2$ and $a$ so that
\[
 e_0=T_{s-1}+a-1,\qquad 1\le a\le s-1,
\]
and let $L=N-s-1$. Then $m=T_s+a+L$. The graph $D_m$ consists of a clique
of order $s$, a vertex $w_0$ adjacent to $a$ vertices of the clique, and
$L$ additional leaves attached to one of these $a$ vertices, say $u$.
Since $e_0\le T_{N-3}$, we have $L\ge1$, with $a=1$ if $L=1$.
For $N\ge8$, the minimality of $N$ gives $e_0\ge T_{N-5}-1$. Hence
$s\ge N-5$, with $e_0=T_s-1$ if $s=N-5$. For $N=4,6$, we have
$s\ge2>N-5$. In particular,
\begin{equation}\label{eq:L}
 1\le L\le4,\qquad
 L=1\ \Longrightarrow\ a=1,\qquad
 L=4\ \Longrightarrow\ a=s-1 .
\end{equation}
Moreover, $s$ and $L$ have opposite parity since $N=s+L+1$ is even.

\Needspace{14\baselineskip}
Let $\lambda=\rho(D_m)$. Since $D_m$ properly contains $K_s$ and has
a dominating vertex, we have $\lambda>s-1$ and
$\lambda\ge(N-1)^{1/2}$, the spectral radius of the spanning star.
The next lemma gives a lower bound for $\lambda$ and a criterion for
comparing $\lambda$ with a given number.

\begin{lem}\label{lem:test}
The following statements hold.

\noindent\textup{(i)} The spectral radius of $D_m$ satisfies
\begin{equation}\label{eq:ray}
 \lambda(\lambda-s+1)\ge\frac{a^2+L}{s}.
\end{equation}
\noindent\textup{(ii)} For $x>s-1$, let $B(x)=x(x+1)$ and $\delta(x)=x-s+1$. Define
\begin{equation}\label{eq:test}
 f_m(x)=\delta(x)\bigl(B(x)-a-L\bigr)-a^2-L+
           \frac{L(a-1)(a+\delta(x))}{B(x)}.
\end{equation}
If $B(x)>L$, then $f_m(x)$ and $x-\lambda$ have the same sign.
\end{lem}
\begin{proof}
For \textup{(i)}, assign coordinate $1$ to the clique vertices,
$a/\lambda$ to $w_0$ and $1/\lambda$ to each of the $L$ additional
leaves. Then \eqref{eq:ray} follows from the Rayleigh quotient bound
\[
 \lambda\left(s+\frac{a^2+L}{\lambda^2}\right)
 \ge s(s-1)+\frac{2(a^2+L)}{\lambda}.
\]

For \textup{(ii)}, let $t=x+1$ and $g=s-a$.
Let $P$ consist of the $s$ clique vertices and $w_0$. The $g$ edges
of $F=\overline{D_m[P]}$ are all incident with $w_0$.
Define a vector $v$ by
\[
 v_u=\frac{B(x)}{B(x)-L},\qquad
 v_{w_0}=p=\frac{t(t-g)}{t^2-g},\qquad
 v_i=1-\frac pt\quad(i\in\Lambda_F(w_0)).
\]
Give every remaining vertex of $P$ coordinate $1$ and every vertex
outside $P$ coordinate $v_u/x$. Since $B(x)>L$ and $t>s>g$,
the vector is positive.
By construction,
\begin{equation}\label{eq:missing}
 (t-L/x)v_u=t,\qquad
 tv_i+\sum_{j\in\Lambda_F(i)}v_j=t\quad(i\in P\setminus\{u\}).
\end{equation}
Write $Y=\sum_{i\in P}v_i$. Every entry of $A(D_m)v-xv$ on $P$ equals
$Y-t$, and all other entries vanish. Summing \eqref{eq:missing} over
$P\setminus\{u\}$ and using $g=s-a$, we obtain
\begin{equation}\label{eq:sum}
 Y-t=\frac{B(x)}{B(x)-L}-\delta(x)-\frac{g(2t-g-1)}{t^2-g}
     =-\frac{B(x)f_m(x)}{(B(x)-L)(t^2-g)}.
\end{equation}
For the last equality, use $t^2-g=B(x)+a+\delta(x)$ and
$t^2-g-g(2t-g-1)=(a+\delta(x))^2$. Taking the inner product of
$A(D_m)v-xv$ with a Perron vector of $D_m$ shows that $Y-t$
and $\lambda-x$ have the same sign.
\end{proof}

For a graph $G$ as in the next lemma, deleting the dominating
vertex $u$ leaves $e_0$ edges and at most $s$ nonisolated vertices.
Thus for $e_0>0$ one can deduce the lemma from the cone identity
and the comparison of walk generating functions in Lemma~2 and
Theorem~9 of Stevanovi\'c \cite{stev}. We give a direct proof
using \eqref{eq:missing}.

\begin{lem}\label{lem:missing}
Let $G$ be a graph of order $N$ and size $m$ with a dominating vertex
$u$ adjacent to at least $L$ leaves. If $\rho(G)\ge\lambda$, then
$G\cong D_m$.
\end{lem}
\begin{proof}
Let $P$ be the set of vertices remaining after we delete $L$ leaves
adjacent to $u$. Then $F=\overline{G[P]}$ has $g=T_{s+1}-(m-L)=s-a$ edges
and $u$ is isolated in $F$. Let $x=\rho(G)$ and $t=x+1$. Then
$B(x)\ge B(\lambda)>L$. Normalize a Perron vector $v$ of $G$ so that
$\sum_{i\in P}v_i=t$. The eigenvalue equations give \eqref{eq:missing}.
In particular,
\[
 \frac1t\sum_{ij\in E(F)}(v_i+v_j)
 =\frac{B(x)}{B(x)-L}-\delta(x)
 \le\frac{g(2t-g-1)}{t^2-g},
\]
where the inequality follows from \eqref{eq:sum} and $f_m(x)\ge0$.

We derive the reverse inequality by considering one edge of $F$ at a
time. For $i\in P\setminus\{u\}$, let $d_i=|\Lambda_F(i)|$. Each neighbor
$j$ of $i$ in $F$ satisfies $v_j\le1-v_i/t$. With $p=t(t-g)/(t^2-g)$,
this gives
\[
 tv_i\ge t-d_i(1-v_i/t),\qquad
 v_i\ge\frac{t(t-d_i)}{t^2-d_i}\ge p,
\]
with the last inequality strict if $d_i<g$. Hence $v_j\le1-p/t$ for
every nonisolated vertex $j$ of $F$. For $ij\in E(F)$, adding the two
equations in \eqref{eq:missing} and using $d_i+d_j-1\le g$ gives
\[
 (t+1)(v_i+v_j)\ge2t-(d_i+d_j-2)(1-p/t)
 \ge2t-(g-1)(1-p/t)=\frac{t(t+1)(2t-g-1)}{t^2-g}.
\]
Summing over $E(F)$ gives the reverse of the upper bound above.
Both inequalities must therefore be equalities on every edge.
If all degrees in $F$ were less than $g$, every nonisolated vertex
would have entry strictly less than $1-p/t$. The first inequality
would then be strict on any edge incident with a vertex of degree
at least two. If the edges were pairwise disjoint, the second would
be strict since $g\ge2$ in this case. Thus some vertex is incident
with all $g$ missing edges. The other $s$ vertices of $P$ form a
clique, and the common endpoint has $s-g=a$ neighbors in this
clique, including $u$. Hence $G\cong D_m$.
\end{proof}

To pass from the order condition to the matching condition, we
will use Tutte's criterion (Theorem~IV of \cite{tutte}).

\begin{thm}[Tutte]\label{thm:tutte}
A graph $G$ has a perfect matching if and only if, for every
$X\subseteq V(G)$, the graph $G-X$ has at most $|X|$ components of
odd order.
\end{thm}

\section{Proof of Theorem~\ref{thm:order}}\label{sec:order}

We will show that every extremal graph in $\cG_m$ satisfies the
hypotheses of Lemma~\ref{lem:missing}. We first use edge exchanges
to partition the vertex set into a clique and an independent set.
We then compare two estimates for the degrees outside the clique.

Let $G$ be any graph of maximum spectral radius in $\cG_m$.
Such a graph exists since $D_m\in\cG_m$ and every graph in $\cG_m$
has at most $m+1$ vertices. Write $n=|V(G)|$ and $z=\rho(G)\ge\lambda$.
Choose a Perron vector $x=(x_i)_{i\in V(G)}$ of $G$ normalized so that
its largest entry is $x_u=1$. Order the vertices by nonincreasing Perron entries, starting
with $u$. Let $C$ consist of the first $c$ vertices, where $c$ is as
large as possible subject to $G[C]$ being complete. Let $J=V(G)\setminus C$.

\begin{lem}\label{lem:structure}
The vertex $u$ is dominating, $2\le c\le s$, and $J$ is independent.
For each $i\in J$, the neighbors of $i$ are the first $b_i$ vertices
of $C$, where $1\le b_i\le c-1$.
\end{lem}
\begin{proof}
Suppose $u$ has a nonneighbor. Since $G$ is connected, there is a path
$uvw$ with $uw\notin E(G)$. Replacing $vw$ by $uw$ preserves
connectivity, since the path $vuw$ replaces $vw$. The change in
the adjacency quadratic form at $x$ is $2(x_u-x_v)x_w\ge0$.
By extremality and the Rayleigh principle, $x$ must also be a Perron
vector of the new graph. This contradicts the eigenvalue equation
at $v$, which has lost the positive term $x_w$. Thus $u$ is dominating.

Now consider an edge $ij$ and a vertex $k$ preceding $i$, with $k\ne j$.
If $kj$ were missing, we could replace $ij$ by $kj$. The edge $ij$
would not be incident with $u$, so $u$ would remain dominating.
The same Rayleigh quotient argument gives a contradiction. It follows
that replacing either endpoint of an edge by an earlier vertex always
gives an edge, provided that the two endpoints remain distinct.

If two vertices of $J$ were adjacent, then every pair among the first
$c+1$ vertices would be adjacent, contrary to the choice of $c$.
Hence $J$ is independent. For $i\in J$, the set $\Lambda_G(i)$
consists of the first $b_i$ vertices of $C$ for some $b_i\ge1$.
If $b_i=c$, then the first vertex of $J$ is also adjacent to all of
$C$, again a contradiction. Since $u$ is dominating, $c\ge2$.
Furthermore,
\[
 T_c+N-c\le T_c+n-c\le m=T_s+a+L<T_{s+1}+N-s-1,
\]
which implies $c\le s$ since $T_j+N-j$ is increasing for $j\ge2$.
\end{proof}

By Lemmas~\ref{lem:missing} and~\ref{lem:structure}, it suffices to
prove that $n=N$ and at least $L$ vertices of $J$ are leaves.
We measure the difference between the clique orders by $d=s-c$.
For the degree estimates, write
\[
 k=T_{d+1},\qquad R=s-2,\qquad r=c-2=R-d,\qquad b=a-1.
\]
For $i\in J$, write $y_i=b_i-1$. Thus $0\le y_i\le r$, and $y_i=0$
precisely when $i$ is a leaf. Counting the edges of $G-\{u\}$ inside
$C\setminus\{u\}$ and between this set and $J$, we obtain
\begin{equation}\label{eq:mass}
 \sum_{i\in J}y_i+n-N=e_0-T_{c-1}=dr+b+k.
\end{equation}
To account both for the excess $n-N$ and for degrees strictly
between $1$ and $c-1$, we define
\[
 \Gamma=(r+1)(n-N)+\sum_{i\in J}y_i(r-y_i).
\]
For fixed $n$ and $c$, a lower bound on $\Gamma$ is equivalent to an
upper bound on $\sum_{i\in J}y_i^2$. The eigenvalue equations give
a bound in the opposite direction.

Let $\varepsilon=z-s+1$, $M=(z+1)\varepsilon$ and
$\eta=L(a-1)(a+\varepsilon)/B(z)$. Since $z\ge\lambda>s-1$ and
$a+\varepsilon\le z$, \eqref{eq:ray} gives
\begin{equation}\label{eq:basic}
 z\varepsilon\ge\frac{a^2+L}{s},\qquad
 0\le\eta\le\frac{Lb}{s}.
\end{equation}

\begin{lem}\label{lem:bound}
For $i\in J$, let $p_i=b_i-zx_i$ and define
$\Psi=\sum_{i\in J}(z-c+1+b_i)p_i$. Then $p_i\ge0$ and
\begin{equation}\label{eq:bound}
 \Gamma+\Psi+kR-d(L+1)+dM\le b(R-b)+\eta .
\end{equation}
\end{lem}
\begin{proof}
Since $zx_i=\sum_{j\in\Lambda_G(i)}x_j\le b_i$, we have $p_i\ge0$.
Write $A=\sum_{i\in C}x_i$ and $S=m-T_c=\sum_{i\in J}b_i$.
The equation at $u$ and the sum of the equations over $C$ give
\[
 zA=B(z)-S+\sum_{i\in J}p_i,\qquad
 (z-c+1)zA=\sum_{i\in J}b_i(b_i-p_i).
\]
For each integer $j$ with $c\le j\le s$, define
$H_j=(z-j+1)B(z)-(z+1)(m-T_j)+(j-1)(N-j)$.
Expanding $\Gamma$ gives
$\sum_{i\in J}b_i^2=cS-(c-1)(N-c)-\Gamma$, so eliminating $A$
yields $H_c=-\Gamma-\Psi$. On the other hand, \eqref{eq:test} gives
$H_s=f_m(z)-\eta-b(R-b)$. The consecutive differences satisfy
\[
 H_{s-i-1}-H_{s-i}=M+s-L-3+i(R+\varepsilon)
 \quad(0\le i<d).
\]
Summing these identities and using $k=d+T_d$, we obtain
\[
 -\Gamma-\Psi=H_c=f_m(z)-\eta-b(R-b)+kR-d(L+1)+dM+T_d\varepsilon.
\]
Now $f_m(z)\ge0$ by Lemma~\ref{lem:test}, since $z\ge\lambda$ and
$B(z)\ge B(\lambda)>L$. This proves \eqref{eq:bound}.
\end{proof}

When $n=N$, exactly $d+L+1$ vertices lie in $J$. Unless at least $L$
are leaves, at least $d+2$ of the $y_i$ are positive. We now complement
Lemma~\ref{lem:bound} with a lower bound on $\Gamma$.

\begin{lem}\label{lem:squares}
Suppose that $r\ge1$ and that either $n>N$ or at least $d+2$ of the
$y_i$ are positive. Let $w=b+k$ and $\Gamma_0=w(r-w)+2(w-1)$.
Then $w\ge1$ and $\Gamma-\Gamma_0$ is a nonnegative even integer.
Moreover, $\Gamma=\Gamma_0$ if and only if $n=N$, $w\ge2$ and the
positive $y_i$ are $d$ copies of $r$ together with $w-1$ and $1$.
\end{lem}
\begin{proof}
Append $n-N$ ones to the sequence $(y_i)_{i\in J}$, and arrange the
resulting terms in nonincreasing order as $h_1,h_2,\ldots$. By
\eqref{eq:mass}, their sum is $dr+w$. At least one term is positive,
so $w\ge1$ if $d=0$, and otherwise $k\ge1$.

Let $q_1,q_2,\ldots$ be the nonincreasing rearrangement of
\[
 \underbrace{r,\ldots,r}_{d\ \mathrm{terms}},\quad w-1,\quad 1,
\]
and pad both sequences with zeros. We claim that
$\sum_{j=1}^i(q_j-h_j)\ge0$ for every $i$. For $i\le d$ this follows
from $h_j\le r$, and for $i\ge d+2$ it follows from equality of the
total sums. For $i=d+1$, the claim follows if $h_{d+2}\ge1$, since
$q_{d+2}\le1$. Otherwise one positive term must be an appended one,
so $dr+w\le dr+1$. Then $w=1$ and both partial sums equal $dr+1$.

Since $(h_j)$ is nonincreasing, summation by parts gives
$\sum_j h_j(q_j-h_j)\ge0$. Also, $\sum_j h_j^2=\sum_{i\in J}y_i^2+n-N$.
By \eqref{eq:mass} and the definitions of $\Gamma$ and $\Gamma_0$,
\[
 \Gamma-\Gamma_0
 =2(n-N)+\sum_j(q_j^2-h_j^2)
 \ge2(n-N)+\sum_j(q_j-h_j)^2.
\]
The difference is even since the two sequences have the same sum
and each integer has the same parity as its square. Equality
$\Gamma=\Gamma_0$ implies $n=N$ and $q_j=h_j$ for all $j$. By
hypothesis at least $d+2$ terms are then positive, so $w\ge2$.
The converse is immediate.
\end{proof}

The parity assertion in Lemma~\ref{lem:squares} will be useful when
$d$ is small. If the upper bound on $\Gamma$ is less than
$\Gamma_0+2$, the equality condition determines all the degrees in $J$.

\begin{proof}[\normalfont\bfseries Proof of Theorem~\ref{thm:order}]
If $s=2$, then $c=2$ and both $G$ and $D_m$ are stars. Suppose $s\ge3$.
If $c=2$, then $G$ is a star and $z=m^{1/2}\le s$, since
$m\le T_s+s+3\le s^2$. Substituting $z^2=m$ in \eqref{eq:test} gives
\[
 0\le f_m(z)=T_{s-1}(z-s)-a(a-1)+\eta<0.
\]
Indeed, if $a=1$, then $m<s^2$ and $\eta=0$. If $a\ge2$, then
$\eta\le4(a-1)/s<a(a-1)$. Hence $c\ge3$.

Suppose that $G\not\cong D_m$. By Lemmas~\ref{lem:missing}
and~\ref{lem:structure}, the hypotheses of Lemma~\ref{lem:squares}
hold. In particular, $w=b+k\ge1$. We distinguish three cases
according to $d=s-c$.

\resetcases
\begin{case}{$d=0$.}
Here $w=b$ and $r=R$. By \eqref{eq:basic} and \eqref{eq:bound},
$0\le\Gamma-\Gamma_0\le Lb/s-2(b-1)<2$, since $L\le4$ and $s\ge3$.
Thus $\Gamma=\Gamma_0$ and $b\ge2$ by Lemma~\ref{lem:squares}.
Now $s\ge4$, so $L<s$ by \eqref{eq:L} and parity, contrary to
$2(b-1)\le Lb/s<b$.
\end{case}

For the remaining cases, $d\ge1$ and $s\ge4$. We first exclude
$a=s-1$. In this case $b=R$ and $L\le s-1$ by \eqref{eq:L} and parity.
As $s-L-3\ge-2$, $R\ge2$ and $T_d\ge d-1$, we have
\[
 kR-d(L+1)=d(s-L-3)+T_dR\ge s-L-3.
\]
Also, $z\varepsilon\ge(s-1)^2/s>2$ by \eqref{eq:basic}, so
$\varepsilon>2/s$ whether $z\le s$ or $z>s$. Thus
\eqref{eq:bound} and \eqref{eq:basic} give
\[
 0\ge s-L-3+M-\eta
 \ge (s-L-1)\left(2-\frac3s\right)+\varepsilon-\frac2s>0.
\]
Consequently $a\le s-2$ and $L\le3$ by \eqref{eq:L}.

\begin{case}{$d=1$.}
Here $w=a$ and $r=s-3$. Substituting $\Gamma_0=a(r-a)+2(a-1)$
in \eqref{eq:bound} gives
\begin{equation}\label{eq:one}
 0\ge \Gamma-\Gamma_0+2s-6-L-a+M+\Psi-\eta .
\end{equation}
By \eqref{eq:basic}, $M>(a^2+L)/s$. The upper bound below is
increasing in $L$, with coefficient $1+(a-2)/s>0$. Hence $L\le s-1$
gives
\[
 \Gamma-\Gamma_0
 < 6-2s+L+a-\frac{a^2-La+2L}{s}
 \le 2-\frac{(s-a-2)(s-a+1)}{s}\le2 .
\]
By Lemma~\ref{lem:squares}, $\Gamma=\Gamma_0$. Hence $n=N$, $a\ge2$
and the positive $y_i$ are $r,a-1,1$. Thus $J$ contains $L-1$ leaves
and $L\ge2$ by \eqref{eq:L}.

Each leaf has entry $1/z$ and is adjacent only to $u$. For
$v\in C\setminus\{u\}$, subtracting the eigenvalue equation at $v$
from that at $u$ gives $(z+1)(1-x_v)\ge(L-1)/z$. Hence
$p_i\ge y_i(L-1)/B(z)$ for $i\in J$. The three positive $y_i$ give
\[
 \sum_{i\in J}y_i(z-r+y_i)
 =z(a+1)+(r-1)(z-a)+(a-1)(a-2)\ge z(a+1).
\]
Thus $\Psi\ge(L-1)(a+1)/(z+1)$. Since $a+\varepsilon\le z-1$
and $L\le3$, we have
\[
 \Psi-\eta\ge\frac{2L-a-1}{z+1}+\frac{L(a-1)}{B(z)}
 \ge\frac{2L-3}{z}-\frac{s-4}{s}.
\]
Indeed, $L(a-1)\ge2L-3$ and $(a-2)/(z+1)\le(s-4)/s$.

Using \eqref{eq:basic} and $a^2/s-a\ge-s/4$ in \eqref{eq:one}, we get
\[
 0\ge\frac{7s}{4}-7-L+\frac{L+4}{s}+\varepsilon+\frac{2L-3}{z}
 \ge\frac{7s}{4}-10+\frac7s+\varepsilon+\frac3z,
\]
where the second inequality uses $L\le3$ and $-1+1/s+2/z<0$.
As $a,L\ge2$, \eqref{eq:basic} gives $\varepsilon\ge6/s^2$ if
$z\le s$, while $\varepsilon>1$ if $z>s$. Since $z>3$ and $z-3\ge\varepsilon>0$,
\[
 \varepsilon+\frac3z
 =5-s+(z-3)\left(1-\frac1z\right)
 >5-s+\frac23\varepsilon\ge5-s+\frac4{s^2}.
\]
Consequently,
\[
 0>\frac{3s}{4}-5+\frac7s+\frac4{s^2}
   =\frac{(s-4)(3s^2-8s-4)}{4s^2}\ge0,
\]
a contradiction.
\end{case}

\Needspace{6\baselineskip}
\begin{case}{$d\ge2$.}
We first show that $R>4d$. Here $s\ge5$ and $L+1\le\min\{R,4\}$,
since $L\le3$ and $s$ and $L$ have opposite parity.
By \eqref{eq:basic}, $M-\eta>(a^2-La+2L)/s>0$.
It follows from \eqref{eq:bound} that
\[
 kR-d(L+1)< b(R-b)\le R^2/4.
\]
Using $L+1\le R$ and $k\ge d+1$ first gives $R>4$.
Using $L+1\le4$ then gives
\[
 (R-4)(4d-R)\le 4kR-16d-R^2<0,
\]
so $R>4d$.

Let $h=w-r$. We claim that $\Gamma+bh\ge2b$. If $h\ge2$, this
follows from $\Gamma\ge0$. If $h\le1$, then $k\ge3$ and
$\Gamma+bh\ge\Gamma_0+bh=2b+k(2-h)-2\ge2b$.
As $M>a^2/s\ge2a-s=2b-R$ and $h=b+k+d-R$,
\eqref{eq:bound} yields
\[
\begin{aligned}
 0&>\Gamma+kR-d(L+1)+d(2b-R)-b(R-b)-\eta\\
  &=\Gamma+bh+(k-d)(R-b)-d(L+1)-\eta\\
  &\ge R-4d>0,
\end{aligned}
\]
where the last inequality uses $\Gamma+bh\ge2b$, $k-d\ge1$,
$\eta\le b$ and $L+1\le4$.
\end{case}

All cases lead to a contradiction. Thus $G\cong D_m$, and the result
follows since $G$ was an arbitrary extremal graph in $\cG_m$.
\end{proof}

\section{Proof of Theorem~\ref{thm:matching}}\label{sec:matching}

Theorem~\ref{thm:order} applies to every graph in $\F_m$ of order
at least $N$. To identify the graphs of smaller order, we give a
short proof of the edge bound of Suil O (Theorem~1.2 of \cite{o})
that also determines the equality cases at orders six and eight.

\begin{lem}\label{lem:order}
Let $G\in\F_m$ have order $n<N$. Then either $m=9$ and
$G\cong K_2\vee4K_1$, or $m=18$ and $G\cong K_3\vee5K_1$.
\end{lem}
\begin{proof}
Since $n\ge4$ is even, write $n=2k+2$ with $k\ge1$.
By Theorem~\ref{thm:tutte}, there is a set $X\subseteq V(G)$ of
size $h$ such that $G-X$ has more than $h$ components of odd order.
Their number has the same parity as $n-h$, so it is at least $h+2$.
Since $G$ is connected and $n$ is even, $X$ is nonempty.
Together with $n-h\ge h+2$, this gives $1\le h\le k$.

At most $T_h+h(n-h)$ edges meet $X$. Since $G-X$ has at least $h+2$
components, it has at most $T_{n-2h-1}$ edges. Indeed, the inequality
$T_b+T_d\le T_{b+d-1}$ for $b,d\ge1$ shows that the sum of the
numbers of edges is largest when one component is complete and
the other $h+1$ components are isolated vertices. Hence
\[
 m\le T_h+h(n-h)+T_{n-2h-1}=T_{n-h-1}+h(h+1).
\]
The right-hand side is strictly convex in $h$. Its values at $1$ and
$k$ are $M_1=T_{n-2}+2$ and $M_k=T_k+k(k+2)$, respectively, and
\[
 M_1-M_k=\frac{(k-1)(k-4)}2 .
\]
Since $n<N$, the definition of $N$ gives $m>M_1$.
Thus $M_k>M_1$, which is possible only for $k=2,3$.
In both cases $M_k=M_1+1$, so $m=M_k$. Strict convexity and
$M_k>M_1$ imply $h=k$. Hence $G-X$ consists of $k+2$ isolated
vertices and every possible edge meeting $X$ is present.
It follows that $G\cong K_k\vee(k+2)K_1$, with $m=9$ for $k=2$
and $m=18$ for $k=3$.
\end{proof}

It remains to compare the two graphs in Lemma~\ref{lem:order} with the
corresponding extremal graphs in Theorem~\ref{thm:order}.

\begin{proof}[\normalfont\bfseries Proof of Theorem~\ref{thm:matching}]
For $m\notin\{9,18\}$, Lemma~\ref{lem:order} gives
$\F_m\subseteq\cG_m$. Since $D_m\in\F_m$, Theorem~\ref{thm:order}
gives the result, including the equality condition.

For $m=9,18$, the triples $(s,a,L)$ are $(3,2,4)$ and $(5,4,4)$,
respectively. Substituting in \eqref{eq:test}, we obtain
\[
 f_9(33/10)=\frac{153821}{43000}>0,\qquad f_{18}(5)=4>0.
\]
For $k=2,3$, the eigenvalue equations on the two parts of
$K_k\vee(k+2)K_1$ show that its spectral radius is the positive root of
$x^2-(k-1)x-k(k+2)=0$. Thus Lemma~\ref{lem:test} gives
\[
 \rho(D_9)<\frac{33}{10}<\frac{1+33^{1/2}}2=\rho(K_2\vee4K_1),
 \qquad
 \rho(D_{18})<5=\rho(K_3\vee5K_1).
\]
By Theorem~\ref{thm:order}, every graph in $\F_m$ of order at least
$N$ has spectral radius strictly less than $\rho(G_m)$ in these two
cases. Lemma~\ref{lem:order} shows that the only remaining graph is
$G_m$, up to isomorphism. This completes the proof.
\end{proof}

\section{Concluding remarks}\label{sec:remarks}

The \emph{deficiency} of a graph $G$ of order $n$ is $n-2\nu(G)$,
the number of vertices left uncovered by a maximum matching.
For even $n$, the absence of a perfect matching is equivalent to
deficiency at least two. We consider what happens when every matching
leaves at least four vertices uncovered.

Let $m\ge5$ and consider connected graphs of even order with $m$
edges and deficiency at least four. Both exceptional graphs in
Lemma~\ref{lem:order} have deficiency two. Thus every graph $G$ in
this family has order at least $N$, and Theorem~\ref{thm:order}
gives $\rho(G)\le\rho(D_m)$, with equality only for $D_m$.

We can determine exactly when this bound is attained. Let $j=N-4$,
so $j\ge2$ is even. A matching in $D_m$ uses at most one edge
incident with the dominating vertex. Matching that vertex to a leaf
shows that $\nu(D_m)=1+\nu(R_{e_0})$. If $e_0\le T_{j-1}$, then
$R_{e_0}$ has at most $j-1$ vertices. If $e_0>T_{j-1}$, then
$R_{e_0}$ contains a clique of order $j-1$ and a vertex outside it
adjacent to a clique vertex. Matching these two vertices and pairing
the remaining $j-2$ clique vertices gives a matching of size $j/2$.
Consequently,
\[
 N-2\nu(D_m)\ge4
 \quad\Longleftrightarrow\quad e_0\le T_{j-1}
 \quad\Longleftrightarrow\quad m\le T_j+4 .
\]
By the minimality of $N$, we have $m\ge T_j+3$. Thus the bound is
attained precisely when $m=5$ or $m\in\{T_j+3,T_j+4\}$ for some
even integer $j\ge4$.

More generally, let $\ell\ge2$ be an integer. A connected graph of
even order with deficiency at least $2\ell$ has at least $2\ell+2$
vertices, so $m\ge2\ell+1$. If $m=2\ell+2$, the graph would have
order $2\ell+2$ and matching number one. It would contain a cycle,
necessarily a triangle. An edge joining the triangle to an outside
vertex and the opposite edge of the triangle would form a matching
of size two, a contradiction. For odd $m\ge2\ell+1$ the star
$K_1\vee mK_1$ has deficiency $m-1$. For even $m\ge2\ell+4$ the graph
$K_1\vee(K_2\cup(m-3)K_1)$ has deficiency $m-4$.

\begin{prob}
For integers $\ell\ge2$ and $m\ge2\ell+1$ with $m\ne2\ell+2$,
give a uniform characterization of the connected graphs of even
order with $m$ edges and deficiency at least $2\ell$ that maximize
the spectral radius.
\end{prob}

\end{document}